\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{hyperref}
\usepackage{url}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{example}{Example}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}

\title{How classical nonexistence tests decide thousands of cyclic rows\\once listed as Open in Gordon's difference-set table}
\author{A. J. Johnson}
\date{Version 1.1, 24 December 2026. Not peer reviewed. Machine-written: no human has checked the
mathematics or the programs.}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
A cyclic $(v,k,\lambda)$ difference set $D$ has $n=k-\lambda$ and satisfies $DD^{(-1)}=n+\lambda\,\mathbb Z_v$ in the group ring.
Four classical families of necessary conditions follow from this identity: contracted (quotient) correlations, field descent, self-conjugacy
of primes of $n$ (Turyn, Mann), and multiplier theorems with fixed translates.
We state each test, give the short argument for its soundness, and describe how several machine lanes applied them in one pipeline to
the cyclic rows of D.~M.~Gordon's table that were Open there in mid December 2026 and not decided by version 2.0 of our record of candidate corrections.
In two lanes covering $20{,}142$ cyclic keys the tests give a certificate of nonexistence for $7{,}397$ keys, listed by $v$ range and by
deciding test in Section~\ref{sec:counts}; a second machine check agrees on all of them. Field descent and Mann--Turyn self-conjugacy used alone decide no row in these sweeps.
Ten worked examples with short arguments are included (three each for the quotient, multiplier and small-orbit correlation tests, one for the fixed-subgroup test).
Many of the decisions were public earlier, and a credit section names the first public source located for them, following version 3.0 of the project's record.
The text, the programs and the arguments were produced by AI systems. No person has checked the mathematics.
\end{abstract}

\section{Scope and status}
\label{sec:scope}

The sources are the ledgers and reports of five machine lanes of our project, named DSCYC-A, DSCYC-B, KUMAR-X, DSSMALL-C and DSSMALL-2.
All were produced by machine, with no human review. A ``No'' in a ledger means that a stated necessary condition was contradicted by a
certificate. ``Open'' means only that the lane produced no exclusion; it makes no claim about existence.
The Multiplier Conjecture is never assumed. The object of study is Gordon's difference set table~\cite{GordonTable}, which continues the tables of Baumert~\cite{Baumert1971} and Lander~\cite{Lander1983}.
``Record'' followed by a version number means a version of our candidate corrections to that table; record~2.0 is~\cite{Record20}, and record~3.0, published on 24 December 2026, is~\cite{Record30}. Record~3.0 is the current version. Like the earlier ones it holds candidate corrections, and no human has checked its mathematics.

The scope of DSCYC-A and DSCYC-B is a frozen inventory of the cyclic keys Open in Gordon's table before its update of 15 December 2026, after subtraction of record~2.0 and of the
exclusions in K.~Kumar's GSI-R-0024 data~\cite{Kumar2026}, split into two disjoint halves of $10{,}071$ keys each.
The subtraction is inherited, not an independent literature search.

``Open'' in this note means Open in that frozen inventory, or without a certificate in the lane, and not Open today. All $7{,}397$ No rows of the two lanes are No rows of record~3.0. Of the $12{,}745$ keys the lanes left Open, $11{,}483$ are No and one, $(578760,6973,84)$, is Yes (a Singer parameter set) in record~3.0, and $1{,}261$ are not rows of it. Two of the last group, $(703,325,150)$ and $(910,405,180)$, were changed to No in Gordon's own table on 15 December 2026 with credit to Arihant Bansal.

The reports of three further lanes, CRIT-CYCA1, CRIT-CYCA2 and CRIT-CYCB, record agreement on $2{,}075$, $2{,}792$ and $2{,}530$ rows, which together are all $7{,}397$ No rows of DSCYC-A and DSCYC-B, with no disagreement and no unchecked row. This is agreement between machine checkers of two model families. It is not human review, and $274$ DSCYC-A rows rest on the $M$-function branch of Gordon and Schmidt's Theorem~3.1 as cited. The critics did not cover the small lanes or KUMAR-X. For those, record~3.0 has all $96$ cyclic No rows of DSSMALL-C, all $52$ of DSSMALL-2 and $2{,}811$ of the $2{,}813$ keys of KUMAR-X as No rows, each with a second machine check; the keys $(1093,169,26)$ and $(3439,1719,859)$ of KUMAR-X are not rows of it.

\section{The identity and the four families of tests}
\label{sec:tests}

Let $D\subset \Z_v$ be a $(v,k,\lambda)$ difference set, $n=k-\lambda$, so $k^2=n+\lambda v$. For $w\mid v$ let $B\colon \Z_w\to\Z_{\ge 0}$ count the elements of $D$ in
each fibre of $\Z_v\to\Z_w$ (each fibre has $v/w$ elements). In the group ring, with $C_w=\sum_{x\in\Z_w}x$ and $B^{*}(x)=B(-x)$,
\begin{equation}\label{eq:proj}
B B^{*} = n\cdot[0] + \lambda\,\tfrac{v}{w}\, C_w .
\end{equation}
Hence $0\le B_i\le v/w$, $\sum_i B_i=k$, $\sum_i B_i^2=n+\lambda v/w$ and $\sum_x B(x)B(x+h)=\lambda v/w$ for every $h\ne0$ in $\Z_w$.
Every nonprincipal character value $X=\chi(B)$ of $\Z_w$ satisfies $X\bar X=n$.

\subsection{Contracted correlations (Baumert and Gordon)}

\textbf{Test C.} Let $G\le(\Z/w)^\times$ and suppose $B$ is constant on $G$-orbits (after a translation). Enumerate all assignments of values in
$[0,v/w]$ to the $G$-orbits, subject to the congruences of Sections~\ref{sec:selfconj}--\ref{sec:quot}, and test the mass, the second moment and the correlation at
one shift per $G$-orbit. If no assignment passes, no $D$ exists.
The lanes cite Baumert and Gordon, Theorems 2.3 and 3.1--3.2~\cite{BaumertGordon2004} for the use of images of a putative set under a multiplier group.
The soundness of Test C itself is only equation~\eqref{eq:proj}; the work is in justifying that $B$ is $G$-invariant, which is the content of the multiplier and quotient arguments below.

\subsection{Field descent (B.~Schmidt)}

\textbf{Test F.} Let $n>1$. For each $w\mid v$, $w>1$, put $F(w,n)=\prod_r r^{e_r}$, where for each prime $r\mid w$ the exponent $e_r$ is computed as follows.
Maximize over primes $q\mid n$, $q\ne r$, capped by the exponent of $r$ in $w$. Let $t$ be the order of $q$ modulo the product of the odd primes dividing $w$ other than $q$,
with a factor $4$ appended when $w$ is even and $q$ is odd. For odd $r$ use $v_r(q^{r-1}-1)+v_r(t)$ with minimum one; for $r=2$ use $v_2(q^2-1)-1+v_2(t)$ with minimum two. The minimum is also the value when there is no such $q$, and an order modulo $1$ is $1$.
(This is the lanes' reading of Definition 2.3.5 in K.-U.~Schmidt's survey~\cite{SchmidtSequences}.)
If
\begin{equation}\label{eq:field}
4\,n\,\varphi(F(w,n)) \;>\; \bigl(\tfrac{v}{w}F(w,n)\bigr)^2
\end{equation}
for some $w$, no $D$ exists (a form for images of the field descent bound; see~\cite{Schmidt1999} and Theorem~3.4 of~\cite{BaumertGordon2004}). Also, for $v=AH$ with $A,H>1$, $\gcd(H,An)=1$, and $F=\gcd(A,F(v,n))$, if $4n\varphi(F)>HF^2$ then no $D$ exists (Theorem 2.3.6 of~\cite{SchmidtSequences}).
Soundness rests on B.~Schmidt's theorem~\cite{Schmidt1999} on cyclotomic integers of absolute value $\sqrt n$; this note quotes both bounds and does not re-derive them. The two Schmidts are different authors. The lanes computed $F(v,n)$ with independent programs and found no exclusion.

\subsection{Self-conjugacy (Turyn, Mann)}
\label{sec:selfconj}

A prime $p\nmid w$ is \emph{self-conjugate} modulo $w$ if $-1\equiv p^j \pmod w$ for some $j$.

\begin{lemma}[Turyn~\cite{Turyn1965}, Mann~\cite{Mann1964}]\label{lem:sc}
Let $w\mid v$, $w>1$, and let $p\mid n$, $p\nmid w$, be self-conjugate modulo $w$, with $e=v_p(n)$. If $e$ is odd there is no difference set. If $e$ is even, then for every nonprincipal $\chi$ of $\Z_w$, $p^{e/2}\mid \chi(B)$ in $\Z[\zeta_w]$. Consequently, with $M=\prod p^{e_p/2}$ over such primes, $wB_i\equiv k\pmod M$ for all $i\in\Z_w$.
\end{lemma}
\begin{proof}
$p$ is unramified in $\Q(\zeta_w)$, and complex conjugation lies in the decomposition group of every prime $P\mid p$. So $v_P(X)=v_P(\bar X)$ and $2v_P(X)=v_P(n)=e$.
Fourier inversion gives $wB_i=k+\sum_{\chi\ne1}\bar\chi(i)\chi(B)\equiv k \pmod M$.
\end{proof}

\textbf{Test S.} The lemma used alone (parity of $e$, and the congruence $wB_i\equiv k$ with the range $[0,v/w]$) is one half of Test~Q below.
DSSMALL-C tested it separately at every nontrivial divisor and found no exclusion; DSCYC-A and DSCYC-B apply it only through the modulus $M$ of the quotient test.

\subsection{Multiplier theorems with fixed translates}
\label{sec:mult}

Let $t$ be a unit modulo $v$ with $D^{(t)}=D+g$ (a numerical multiplier). Sufficient conditions the lanes use:
\begin{itemize}
\item \textbf{First Multiplier Theorem}: $p$ prime, $p\mid n$, $p>\lambda$, $p\nmid v$ gives $t=p$~\cite{Hall1947,Lander1983}.
\item \textbf{Second-multiplier form} (called McFarland, DSNC or survey in the certificates; DSNC is an earlier lane of this project): $n_1\mid n$, $\gcd(n_1,v)=1$, $n_1>\lambda$, and $t$ is a power of $p$ modulo $v$ for each prime $p\mid n_1$ (or $p$ is self-conjugate modulo $v$). 
\item \textbf{Common power} (McFarland, as Theorem~5.1 of Gordon~\cite{Gordon2023}): $\gcd(v,n)=1$ and $t$ is a power modulo $v$ of every prime dividing $n$.
\item \textbf{Gordon and Schmidt, Theorem~3.1}~\cite{GordonSchmidtSurvey} (`survey' in the certificates): $d\mid n$, each prime $u\mid d$ has $t$ as a power modulo $v$ or is self-conjugate modulo the $u$-free part of $v$, and with $L=d/\gcd(d,v)$ either $L>\lambda$ or $\gcd(v,M(n/L,\lfloor k/L\rfloor))=1$. Here $M(\cdot,\cdot)$ is the recursively defined function of that survey, not the modulus $M$ of Lemma~\ref{lem:sc}.
\end{itemize}
The certificate records the branch and $d$. This note quotes the last two and does not re-derive them.
\begin{lemma}[proof of the second-multiplier form]
Let $n_1\mid n$ and $t$ satisfy the second-multiplier hypothesis. Then $T=D^{(t)}D^{*}-\lambda\,\Z_v$ has all character values divisible by $n_1$; inversion, with $\gcd(n_1,v)=1$, gives $T\ge0$ with $\sum T=n$ and $\sum T^2=n^2$, so $T=n\cdot[g]$ and $D^{(t)}=D+g$.
\end{lemma}
\begin{proof}[Sketch]
For nonprincipal $\chi$ and $X=\chi(D)$, $v_P(\sigma_t(X)\bar X)\ge v_P(n_1)$ at every $P$ over a prime $p$ of $n_1$: if $t$ is a power of $p$ then $\sigma_t$ fixes $P$ and the left side is $v_P(X\bar X)=v_P(n)$; if $p$ is self-conjugate modulo $v$ then every valuation of $X$ above $p$ is $v_p(n)/2$, for every $t$. The principal value of $T$ is $k^2-\lambda v=n$. So the coefficients of $T$ are multiples of $n_1>\lambda$ and at least $-\lambda$, hence $\ge 0$. All character values of $T$ have modulus $n$, so Parseval gives $\sum T^2=n^2$, and with $\sum T=n$ and $T\ge0$ only one coefficient is nonzero. Multiplying $D^{(t)}D^{*}=n[g]+\lambda\Z_v$ by $D$ gives $D^{(t)}=D+g$.
\end{proof}
By McFarland and Mann~\cite{McFarlandMann} a numerical multiplier fixes some translate $D'$ of $D$ (the incidence matrix intertwines the point and block permutations, so their traces agree). A translate fixed by $t$ is fixed by every power of $t$. Then $D'$ is a union of orbits of $x\mapsto tx$, and with $f=\gcd(t-1,v)$, $i=v/f$, $r=|D'\cap\ker(t-1)|$:
\begin{description}
\item[mass] $k$ must be a subset sum of the orbit sizes.
\item[index] Each $x\in D'$ off $\ker(t-1)$ gives $(tx,x)$, a nonzero difference in the image of $t-1$ (order $i$), and each such difference occurs $\lambda$ times, so there are at most $(i-1)\lambda$ such $x$. So $r\ge k-(i-1)\lambda$. Take the quotient $\Z_i$ of $\Z_v$ by $\ker(t-1)$, where $r$ is the value of the image of $D'$ at $0$; Cauchy--Schwarz on the other $i-1$ values gives $(ir-k)^2\le(i-1)^2n$.
\item[cosets] If $i$ is prime and $i\mid f$, the image of $t-1$ (order $i$) lies in its kernel, so every orbit off the kernel is a full coset of the image. For $y\ne0$ in the image, each $x\in D'$ off the kernel has $x+y\in D'$, so $\lambda\ge k-r$, that is $r\ge n$.
\item[fixed] If $t$ has multiplicative order $p$ modulo $v$, $p$ prime: orbits off the fixed subgroup have length $p$, so $r\equiv k\pmod p$, and for each $y\ne0$ in the fixed subgroup the number of ordered pairs $(x,x+y)$ of $D'$ inside it is $\equiv\lambda\pmod p$, so $r(r-1)\ge(f-1)(\lambda\bmod p)$. The complement (parameters $v,v-k,v-2k+\lambda$) obeys the same.
\end{description}

\subsection{Quotient certificates (Kumar)}
\label{sec:quot}

\begin{theorem}[Quotient test, K.~Kumar GSI-R-0024~\cite{Kumar2026}, as adapted by DSNC, an earlier lane of this project]\label{thm:quot}
Let $w\mid v$, $w>1$, $\gcd(w,n)=1$, and $a$ a unit mod $w$ such that for each prime $p\mid n$ either $a\in\langle p\rangle$ or $-1\in\langle p\rangle$ in $(\Z/w)^\times$. Let $M$ be as in Lemma~\ref{lem:sc}. Then, after translating $D$:
\begin{enumerate}
\item $B(ax)=B(x)$; $0\le B_i\le v/w$; $\sum B_i=k$; $\sum B_i^2=n+\lambda v/w$; $wB_i\equiv k\pmod M$.
\item For every $a$-orbit of size $s$ with value $x$: $s\,(wx-k)^2\le n\,w(w-1)$.
\end{enumerate}
If no vector $B$ meets these, there is no $D$. (If some $p$ with $-1\in\langle p\rangle$ has odd $v_p(n)$, Lemma~\ref{lem:sc} already excludes the row.)
\end{theorem}
\begin{proof}[Sketch]
$T=B^{(a)}B^*-\lambda(v/w)C_w$ has every character value divisible by $n$ (this is the multiplier argument of Section~\ref{sec:mult} applied at level $w$); inversion with $\gcd(w,n)=1$ gives integer coefficients of $T/n$, whose character values have modulus one. By Parseval $\sum_g (T/n)(g)^2=1$, so $T/n=\pm[g]$, and the principal character value $(k^2-\lambda v)/n=1$ gives the sign $+$. Multiplying $B^{(a)}B^{*}=n[g]+\lambda\tfrac vw C_w$ by $B$ and using~\eqref{eq:proj} gives $B^{(a)}=B+g$, the translate of $B$ by $g$. Let $s=\sum_x xB(x)\in\Z_w$. Then $as=s+kg$. Since $k^2\equiv n\pmod w$ and $\gcd(n,w)=1$, $k$ is a unit, so a translate of $B$ has $s=0$, and for it $kg=0$, hence $g=0$. Part (2): $\sum_i(wB_i-k)^2=w(wQ-k^2)=w\,n\,(w-1)$ with $Q=n+\lambda v/w$.
\end{proof}
The levels used are all $w\mid v$ with $\gcd(w,n)=1$ (at $w=1$ there is only the identity $k^2=n+\lambda v$). DSCYC-A uses the exact moment pair on proper images with at most $60$ orbits, within a node budget; a failed budget leaves only bounds and never yields a No.

\subsection{Fixed-subgroup extension}

\textbf{Test X.} With $a$ as above and $t=a^e$ of prime order $p$, let $F\le\Z_w$ be its fixed subgroup. For $y\in F$ the function $B(x)B(x+y)$ is constant on $t$-orbits; orbits off $F$ have length $p$. Therefore the restriction $B|_F$ satisfies $\sum_F B\equiv k$ and $\sum_{x\in F}B(x)B(x+y)\equiv\lambda v/w\ (y\ne0)$, $\equiv n+\lambda v/w\ (y=0)$ modulo $p$. The lanes enumerate all residue assignments on the $a$-orbits in $F$; if none survives, no $D$ exists.

\section{Pipeline and counts}
\label{sec:counts}

In DSCYC-A the order within each key is: field descent, quotient moments at all coprime levels, proved numerical multipliers, contracted full correlation (up to $30$ orbits), fixed-subgroup correlation; the first test that excludes the key is recorded. DSCYC-B ran the same families in a bounded form
(full correlation limited to $w\le1000$ and $45$ orbits, which found none). So the ``first deciding test'' columns depend on the order and on the limits and are \emph{not} intrinsic strengths of the tests.
The tables below are generated by program from the ledgers.
Totals in DSCYC-A: $4{,}867$ No and $5{,}204$ Open; DSCYC-B: $2{,}530$ No and $7{,}541$ Open. The four ledgers of DSCYC-A, DSCYC-B, DSSMALL-C and DSSMALL-2 contain $7{,}516$ distinct cyclic No keys. A zero in a table is a zero count of recorded certificates, not a statement that the test ran without limits on every key.

\begin{table}[ht]\centering\small
\caption{Cyclic rows of the two DSCYC lanes (disjoint halves of one scope) by $v$ and first recorded deciding test. Every No row was machine-checked by a second lane; no human review.}\label{tab:ab}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrrrrr}\toprule
First recorded deciding test & $v<10^3$ & $10^3\le v<10^4$ & $10^4\le v<10^5$ & $10^5\le v<3\cdot10^5$ & $3\cdot10^5\le v<10^6$ & Total \\\midrule
Schmidt field descent & 0 & 0 & 0 & 0 & 0 & 0 \\
Mann--Turyn self-conjugacy alone & 0 & 0 & 0 & 0 & 0 & 0 \\
Quotient moments & 0 & 0 & 430 & 910 & 1,967 & 3,307 \\
Proved numerical multiplier & 0 & 11 & 171 & 365 & 781 & 1,328 \\
Contracted full correlation & 0 & 8 & 327 & 633 & 1,208 & 2,176 \\
Fixed-subgroup correlation & 0 & 12 & 100 & 170 & 304 & 586 \\
\midrule
Total No & 0 & 31 & 1,028 & 2,078 & 4,260 & 7,397 \\
Open (no certificate) & 2 & 151 & 2,002 & 3,559 & 7,031 & 12,745 \\
Keys in lane & 2 & 182 & 3,030 & 5,637 & 11,291 & 20,142 \\
\bottomrule\end{tabular}}
\end{table}

\begin{table}[ht]\centering\small
\caption{Lane DSCYC-A (stages in order: quotient moments, numerical multipliers, full correlation, fixed subgroup; bounded, stopping at the first recorded No). Every No row was machine-checked by a second lane; no human review.}\label{tab:a}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrrrrr}\toprule
First recorded deciding test & $v<10^3$ & $10^3\le v<10^4$ & $10^4\le v<10^5$ & $10^5\le v<3\cdot10^5$ & $3\cdot10^5\le v<10^6$ & Total \\\midrule
Schmidt field descent & 0 & 0 & 0 & 0 & 0 & 0 \\
Mann--Turyn self-conjugacy alone & 0 & 0 & 0 & 0 & 0 & 0 \\
Quotient moments & 0 & 0 & 190 & 421 & 941 & 1,552 \\
Proved numerical multiplier & 0 & 8 & 97 & 218 & 450 & 773 \\
Contracted full correlation & 0 & 8 & 327 & 633 & 1,208 & 2,176 \\
Fixed-subgroup correlation & 0 & 7 & 61 & 105 & 193 & 366 \\
\midrule
Total No & 0 & 23 & 675 & 1,377 & 2,792 & 4,867 \\
Open (no certificate) & 1 & 68 & 840 & 1,442 & 2,853 & 5,204 \\
Keys in lane & 1 & 91 & 1,515 & 2,819 & 5,645 & 10,071 \\
\bottomrule\end{tabular}}
\end{table}

\begin{table}[ht]\centering\small
\caption{Lane DSCYC-B (full correlation bounded to $w\le1000$ and 45 orbits, and found none). Every No row was machine-checked by a second lane; no human review.}\label{tab:b}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrrrrr}\toprule
First recorded deciding test & $v<10^3$ & $10^3\le v<10^4$ & $10^4\le v<10^5$ & $10^5\le v<3\cdot10^5$ & $3\cdot10^5\le v<10^6$ & Total \\\midrule
Schmidt field descent & 0 & 0 & 0 & 0 & 0 & 0 \\
Mann--Turyn self-conjugacy alone & 0 & 0 & 0 & 0 & 0 & 0 \\
Quotient moments & 0 & 0 & 240 & 489 & 1,026 & 1,755 \\
Proved numerical multiplier & 0 & 3 & 74 & 147 & 331 & 555 \\
Fixed-subgroup correlation & 0 & 5 & 39 & 65 & 111 & 220 \\
\midrule
Total No & 0 & 8 & 353 & 701 & 1,468 & 2,530 \\
Open (no certificate) & 1 & 83 & 1,162 & 2,117 & 4,178 & 7,541 \\
Keys in lane & 1 & 91 & 1,515 & 2,818 & 5,646 & 10,071 \\
\bottomrule\end{tabular}}
\end{table}

\begin{table}[ht]\centering\small
\caption{Lane DSSMALL-C, cyclic keys with $v<10^4$. Every No row is a No row of record 3.0, which names a second machine check; no human review.}\label{tab:c}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrrrrr}\toprule
First recorded deciding test & $v<10^3$ & $10^3\le v<10^4$ & $10^4\le v<10^5$ & $10^5\le v<3\cdot10^5$ & $3\cdot10^5\le v<10^6$ & Total \\\midrule
Schmidt field descent & 0 & 0 & 0 & 0 & 0 & 0 \\
Mann--Turyn self-conjugacy alone & 0 & 0 & 0 & 0 & 0 & 0 \\
Quotient moments & 0 & 61 & 0 & 0 & 0 & 61 \\
Proved numerical multiplier & 0 & 13 & 0 & 0 & 0 & 13 \\
Contracted full correlation & 0 & 11 & 0 & 0 & 0 & 11 \\
Fixed-subgroup correlation & 0 & 10 & 0 & 0 & 0 & 10 \\
Other (lattice catalog, character slice, Lander) & 0 & 1 & 0 & 0 & 0 & 1 \\
\midrule
Total No & 0 & 96 & 0 & 0 & 0 & 96 \\
Open (no certificate) & 0 & 158 & 0 & 0 & 0 & 158 \\
Keys in lane & 0 & 254 & 0 & 0 & 0 & 254 \\
\bottomrule\end{tabular}}
\end{table}

\begin{table}[ht]\centering\small
\caption{Lane DSSMALL-2, the cyclic keys that DSSMALL-C left Open. Every No row is a No row of record 3.0, which names a second machine check; no human review.}\label{tab:s2}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrrrrr}\toprule
First recorded deciding test & $v<10^3$ & $10^3\le v<10^4$ & $10^4\le v<10^5$ & $10^5\le v<3\cdot10^5$ & $3\cdot10^5\le v<10^6$ & Total \\\midrule
Schmidt field descent & 0 & 0 & 0 & 0 & 0 & 0 \\
Mann--Turyn self-conjugacy alone & 0 & 0 & 0 & 0 & 0 & 0 \\
Other (lattice catalog, character slice, Lander) & 0 & 52 & 0 & 0 & 0 & 52 \\
\midrule
Total No & 0 & 52 & 0 & 0 & 0 & 52 \\
Open (no certificate) & 0 & 106 & 0 & 0 & 0 & 106 \\
Keys in lane & 0 & 158 & 0 & 0 & 0 & 158 \\
\bottomrule\end{tabular}}
\end{table}

\begin{table}[ht]\centering\small
\caption{No rows of DSCYC-A and DSCYC-B split by whether the parameters are those of a cyclic Hadamard difference set ($v\equiv3\bmod4$, $k=(v\mp1)/2$). Every No row was machine-checked by a second lane; no human review.}\label{tab:had}
\begin{tabular}{lrrrr}\toprule
 & \multicolumn{2}{c}{DSCYC-A} & \multicolumn{2}{c}{DSCYC-B} \\
First recorded deciding test & Hadamard & other & Hadamard & other \\\midrule
Quotient moments & 872 & 680 & 945 & 810 \\
Proved numerical multiplier & 135 & 638 & 139 & 416 \\
Contracted full correlation & 566 & 1,610 & 0 & 0 \\
Fixed-subgroup correlation & 122 & 244 & 77 & 143 \\
\midrule
Total No & 1,695 & 3,172 & 1,161 & 1,369 \\
\bottomrule\end{tabular}
\end{table}

\begin{table}[ht]\centering\small
\caption{Kumar's stated GSI-R-0024 cyclic exclusions inside the post-2.0 Open inventory (lane KUMAR-X), by $v$. These keys are not in DSCYC-A or DSCYC-B. Of the 2,813 keys, 2,811 are No rows of record 3.0 and two are not rows of it; no human review.}\label{tab:kumar}
\resizebox{\linewidth}{!}{\begin{tabular}{lrrrrrr}\toprule
Evidence & $v<10^3$ & $10^3\le v<10^4$ & $10^4\le v<10^5$ & $10^5\le v<3\cdot10^5$ & $3\cdot10^5\le v<10^6$ & Total \\\midrule
Congruence certificate & 0 & 59 & 499 & 857 & 1,385 & 2,800 \\
Paper reference & 0 & 13 & 0 & 0 & 0 & 13 \\
\bottomrule\end{tabular}}
\end{table}

Table~\ref{tab:ab} gives both lanes together, Tables~\ref{tab:a} and~\ref{tab:b} each lane, Tables~\ref{tab:c} and~\ref{tab:s2} the small lanes, and Table~\ref{tab:kumar} Kumar's exclusions. Table~\ref{tab:had} splits the No rows into Hadamard-parameter and other keys. Two readings of the tables. First, field descent and Mann--Turyn used alone decide $0$ rows in every lane; the Mann--Turyn lemma contributes only through $M$ in the quotient and correlation stages. Second, DSSMALL-C and DSSMALL-2 overlap the DSCYC scopes: $182$ DSSMALL-C keys ($91$ in each of DSCYC-A and DSCYC-B) are in both. Table~\ref{tab:ab} was not deduplicated against the small lanes.

\section{Worked examples}
\label{sec:examples}

Every number below is recomputed by the program \texttt{anc/examples.py}. Hand checking needs only the arithmetic stated. None of the arguments has had human review. Unless a source is named, record~3.0 names our own record~2.2 (17 December 2026)~\cite{Record22} as the first public source it located for the row, and no other public statement.

\subsection{Quotient certificates}

\begin{example}[$(1293,324,81)$, mass]
(a row of Kumar's GSI-R-0024 list, here from the DSSMALL-C replay; first public: Kumar, 7 December 2026). 
$v=3\cdot431$, $n=243=3^5$, $w=431$, fibres of size $3$. Since $3^{43}\equiv1\pmod{431}$ and $43$ is prime, $\langle3\rangle$ has odd order $43$, so $-1\notin\langle3\rangle$, $3$ is not self-conjugate, $M=1$, and $a=3$. The $a$-orbits on $\Z_{431}$ are $\{0\}$ and ten orbits of size $43$. With $x_0=B(0)$, $k=324=x_0+43s$ forces $x_0\equiv324\equiv23\pmod{43}$, but $x_0\in[0,3]$. Contradiction.
\end{example}

\begin{example}[$(1313,288,63)$, mass with $M=3$]
(first public: D.~Schneider, solverz, 30 November 2026~\cite{Solverz}; also in Kumar's GSI-R-0024 list, here from the DSSMALL-C replay). 
$v=13\cdot101$, $n=225=3^25^2$, $w=101$, fibres of size $13$. Here $3^{50}\equiv-1\pmod{101}$, so $3$ is self-conjugate; $v_3(n)=2$ gives $M=3$ and $101B_i\equiv288\equiv0\pmod3$, so $B_i\equiv0\pmod3$ for all $i$. The prime $5$ has order $25$ modulo $101$ (odd), so $a=5$ and the orbits are $\{0\}$ and four of size $25$. From $288=x_0+25s$ we get $x_0\equiv13\pmod{25}$, and the range $[0,13]$ leaves $x_0=13$. But $13\not\equiv0\pmod3$. Contradiction. This shows the role of Lemma~\ref{lem:sc}: without $M$ the row survives this step.
\end{example}

\begin{example}[$(2068,637,196)$, moments]
(a row of Kumar's GSI-R-0024 list, here from the DSSMALL-C replay; first public: Kumar, 7 December 2026). 
$v=44\cdot47$, $n=441=3^27^2$, $w=47$, fibres of size $44$. Both $3^{23}\equiv7^{23}\equiv1\pmod{47}$, so $a$ generates the squares (order $23$), $M=1$, and the orbits are $\{0\}$, the squares and the nonsquares. Let the values be $x_0,x_1,x_2\in[0,44]$. Then $x_0+23(x_1+x_2)=637$ and $x_0^2+23(x_1^2+x_2^2)=n+44\lambda=9065$. From the first, $x_0\equiv16\pmod{23}$, so $x_0\in\{16,39\}$.
For $x_0=16$: $x_1+x_2=27$, $x_1^2+x_2^2=383$, so $x_1x_2=173$ and the discriminant $27^2-4\cdot173=37$ is not a square.
For $x_0=39$: $x_1+x_2=26$, $x_1^2+x_2^2=328$, so $x_1x_2=174$ and the discriminant $676-696<0$. No solution.
\end{example}

\subsection{Numerical multipliers}

\begin{example}[$(26101,4176,668)$, mass]
$v=43\cdot607$, $n=3508=2^2\cdot877$, and $p=877>\lambda$, $p\nmid v$: $t=877$ is a multiplier (First Multiplier Theorem). The orbits of $x\mapsto877x$ on $\Z_v$ have sizes $1$ (one), $21$ (two), $101$ (six) and $2121$ (twelve), total $1+42+606+25452=26101$. For a fixed translate, $k=4176$ must be a subset sum. Suppose $m$ orbits of size $2121$ are used: $m\le1$ gives at most $2121+(606+42+1)=2770<4176$; $m\ge2$ gives at least $4242>4176$. No subset sum.
\end{example}

\begin{example}[$(3333,833,208)$, index]
$v=3\cdot11\cdot101$, $n=625=5^4$, $n_1=n>\lambda$, $\gcd(n,v)=1$, and $t=1112\equiv5^{25}\pmod{3333}$ is a power of $5$, so $t$ is a multiplier (second-multiplier form; also the common-power form, which the certificate names). $f=\gcd(1111,3333)=1111$, $i=3$. The index bound gives $r\ge833-2\cdot208=417$, while $(3r-833)^2\le4\cdot625=2500$ forces $r\le(833+50)/3<295$. Contradiction.
\end{example}

\begin{example}[$(5317,1329,332)$, fixed]
$v=13\cdot409$, $n=997$ prime $>\lambda$, $t=1977\equiv997^3\pmod v$, so a multiplier of order $17$. The fixed subgroup has $f=\gcd(1976,5317)=13$ elements, other orbits have length $17$. Then $r\equiv1329\equiv3\pmod{17}$ with $r\le13$ gives $r=3$, but $r(r-1)=6<(f-1)(\lambda\bmod17)=12\cdot9=108$. Contradiction.
\end{example}

\subsection{Contracted full correlation}

Many rows in the DSCYC-A full-correlation ledger have exactly $3$ orbits, namely $\{0\}$ and the squares and nonsquares of a prime $w\equiv3\pmod 4$. Their $a$ comes from a multiplier given by Gordon and Schmidt's Theorem~3.1, which this note does not re-derive. In each example below $d$ is a prime divisor of $n$ with $d<\lambda$ and $d\nmid v$, so the First Multiplier Theorem does not apply; $L=d$, $t=d$, and the value of the function $M(n/d,\lfloor k/d\rfloor)$ is quoted from a referee lane of this project and is coprime to $v$. For these shapes the correlation at every nonzero shift is a consequence of the mass and moment equations (the correlation is symmetric under $h\mapsto-h$ and invariant under $a$, and $-1$ is a nonsquare, so it is constant on $\Z_w\setminus\{0\}$ and it sums to $k^2-Q$), so the exclusion is an integer solve; the correlation equations matter in the larger certificates, which have up to $30$ orbits and are replayed by program.

\begin{example}[$(19177,6393,2131)$]
$n=4262=2\cdot2131$, $d=2131$, $\lfloor k/d\rfloor=3$, $M(2,3)=42$. $w=151$, fibres of size $127$, $t=2131\equiv17\pmod{151}$ of order $75$. $x_0+75(x_1+x_2)=6393$ and $x_0^2+75(x_1^2+x_2^2)=4262+127\cdot2131=274899$. So $x_0\equiv18\pmod{75}$, $x_0\in\{18,93\}$.
$x_0=18$: $x_1+x_2=85$, $x_1^2+x_2^2=3661$, $x_1x_2=1782$, discriminant $7225-7128=97$, not a square.
$x_0=93$: $x_1+x_2=84$, $x_1^2+x_2^2=3550$, $x_1x_2=1753$, discriminant $7056-7012=44$, not a square.
\end{example}

\begin{example}[$(87361,23296,6212)$]
$n=17084=4\cdot4271$, $d=4271$, $\lfloor k/d\rfloor=5$, $M(4,5)=6510$. $w=439$, fibres of size $199$, $t=4271\equiv320\pmod{439}$ of order $219$, orbits $1,219,219$. The second moment is $17084+199\cdot6212=1253272$. Only $x_0=82$ meets the mass congruence. Then $x_1+x_2=106$, $x_1^2+x_2^2=5692$, $x_1x_2=2772$, discriminant $11236-11088=148$, not a square.
\end{example}

\begin{example}[$(62611,16696,4452)$]
$n=12244=4\cdot3061$, $d=3061$, $\lfloor k/d\rfloor=5$, $M(4,5)=6510$. $w=127$, fibres of size $493$, $t=3061\equiv13\pmod{127}$ of order $63$, orbits $1,63,63$. The second moment is $12244+493\cdot4452=2207080$. The values of $x_0$ that meet the mass congruence are $1,64,127,190,253,316,379,442$, and the discriminants are, in this order, $-159$, $240$, $385$, $276$, $-87$, $-704$, $-1575$, $-2700$. None is a square.
\end{example}

\subsection{Fixed-subgroup correlation}

In general these certificates enumerate residue assignments on the fixed subgroup by program. One of them has a short argument.

\begin{example}[$(1189,297,74)$]
(first public: D.~Schneider, solverz, 30 November 2026~\cite{Solverz}; also public in our record~2.2).
$w=v=29\cdot41$. Since $n=223$ is prime, $223>\lambda$ and $223\nmid v$, $a=223$ is a multiplier (First Multiplier Theorem). Its order modulo $v$ is $35$, and $t=a^7\equiv1103$ has order $5$ and a fixed subgroup of order $29$. A translate fixed by $a$ is fixed by $t$; let $r$ be the number of its elements in the fixed subgroup. Then $r\equiv297\equiv2\pmod5$, and $r(r-1)\ge28\cdot(74\bmod5)=112$ forces $r\ge12$. The complement ($k'=892$, $\lambda'=669$, $669\bmod5=4$, $r'=29-r$) forces $r'\ge12$, so $r\le17$. Thus $r\in\{12,17\}$. On the fixed subgroup the map $a$ has one fixed point and four orbits of length $7$, so $r\in\{0,1,7,8,14,15,21,22,28,29\}$, and $r\equiv2\pmod5$ leaves $r\in\{7,22\}$, disjoint from $\{12,17\}$. Contradiction.
\end{example}

\subsection{Field descent and self-conjugacy}

No row in any lane is recorded as decided by field descent or by Mann--Turyn alone, so there is no example. We do not infer that the tests are weak in general; the result is about this inventory and this pipeline order.

\section{Prior art and credit}
\label{sec:credit}

The first public source of each row is taken from record~3.0~\cite{Record30}, which names one for every row it holds, with the later public statements it located (``also public'' below). The statements are about the public records that were searched, not about the whole literature, and no priority claim is made for any row. For $4{,}485$ of the $7{,}397$ No rows of DSCYC-A and DSCYC-B, record~3.0 located no earlier source and names our record~2.2 of 17 December 2026~\cite{Record22}. For the other $2{,}912$ it names an earlier one:

\begin{itemize}
\item \textbf{Baumert and Gordon}~\cite{BaumertGordon2004}: besides the method, record~3.0 names Table~4 of the arXiv version of this paper (30 April 2003) as the first public source for $(1615,270,45)$, $(2233,217,21)$ and $(4401,176,7)$, which are No rows of DSCYC-A.
\item \textbf{N.~Miller}, Table~2 of~\cite{Miller2025} (13 November 2025): $(5859,203,7)$; DSCYC-A reproduces it by a numerical multiplier.
\item \textbf{D.~Schneider, solverz}~\cite{Solverz} (experiments E20 and E21, commit \texttt{1609c81a}, 30 November 2026): record~3.0 names it as the first public source for $52$ of the No rows here ($49$ in DSCYC-A, $3$ in DSCYC-B, among them the worked example $(1189,297,74)$), all $52$ also public in our record~2.2, and for the worked example $(1313,288,63)$, also public in Kumar's GSI-R-0024. The lanes reproduce those verdicts.
\item \textbf{Zhang, Hang and Li}~\cite{ZHL2026} (10 December 2026): $2{,}856$ rows, $1{,}695$ in DSCYC-A and $1{,}161$ in DSCYC-B. These are exactly the No rows with cyclic Hadamard parameters (Table~\ref{tab:had}). The paper states that no cyclic $(N,(N-1)/2,(N-3)/4)$ difference set exists for any $N\le10^6$ outside the Paley, twin-prime and $2^m-1$ families. According to two machine readings in this project, its Theorem~1 leaves a list of $5{,}712$ residual periods, and the exclusions for those are reported from the authors' archive; the supplement with the data for each period was not available to us. The credit is for the statement on the whole range. The rows here reproduce the verdicts by the certificates of Section~\ref{sec:tests}.
\end{itemize}

The tests, the small lanes and Kumar's list have these further sources.

\begin{itemize}
\item \textbf{K.~Kumar, GSI-R-0024} (7 December 2026)~\cite{Kumar2026} gives the quotient test of Theorem~\ref{thm:quot} and cyclic exclusion data. The KUMAR-X lane took the $2{,}813$ of these exclusions that were Open in Gordon's table and not decided by record~2.0, and reproduces $2{,}804$ of them: all $2{,}800$ congruence certificates and four of the $13$ paper references. The other nine were not reproduced, and no disagreement was found. By commit dates, $101$ rows trace to an earlier repository commit by Kumar of 6 December 2026, nine to a commit of 7 December and $2{,}703$ to the dataset of 7 December. Of the $2{,}811$ rows that are in record~3.0, it names Kumar as first public for $2{,}803$, solverz for five and the 1997 paper below for three. The last eight are also public in Kumar's list.
\item Those exclusions were subtracted from the DSCYC scope, so DSCYC-A and DSCYC-B contain none of them. Kumar's list includes $601$ keys with Hadamard parameters ($597$ congruence certificates, $4$ paper references), which are earlier than~\cite{ZHL2026}.
\item \textbf{A.~Vera L\'opez and M.~A.~Garc\'ia S\'anchez, 1997}~\cite{VeraLopezGarciaSanchez1997}: record~3.0 names Table~1 of this paper as the first public source for $(1111,111,11)$ (as reported in Kumar's GSI-R-0004), $(1561,105,7)$ and $(2185,105,5)$. For all three it names as also public Kumar's record GSI-R-0004 (16 November 2026), which attributes them to this paper, the README of his data repository and GSI-R-0024 (both 7 December 2026). A machine reading of the scanned Table~1 in this project reports $(1561,105,7)$ and $(2185,105,5)$ on page 102 and $(1111,111,11)$ on page 103.
\item \textbf{DSSMALL-C} records $96$ No rows for cyclic $v<10^4$. Record~3.0 names as first public Kumar's GSI-R-0024 for $54$ of them, the 1997 paper for $2$ (the keys $(1561,105,7)$ and $(2185,105,5)$ above), solverz for $7$, Baumert and Gordon for $3$, Miller for $1$ and our record~2.2 for $29$. Of the seven solverz rows, five are also public in GSI-R-0024 and two in our record~2.2. DSCYC-A reproduces $19$ of the $96$ and DSCYC-B $8$. Of the $52$ cyclic No rows of \textbf{DSSMALL-2}, it names Kumar (GSI-R-0020, 6 December 2026; also public in his README and GSI-R-0024) for one and our record~2.2 for $51$.
\item \textbf{Leung, Ma and Schmidt, 2010}~\cite{LMS2010}: DSSMALL-C excludes $(1288,352,96)$ by Theorem~1.3 of this paper, so the decision is within the scope of that theorem. We did not find the parameters listed there, and record~3.0 names its own version~2.2 for the row.
\item \textbf{Rows the lanes left Open.} Of the $11{,}484$ such rows that record~3.0 decides, it names as first public Zhang, Hang and Li for $2{,}690$, Leung, Ma and Schmidt (2004)~\cite{LMS2004} for $133$, Leung, Ma and Schmidt (2010)~\cite{LMS2010} for one, solverz for $75$, Miller for $7$, J.~Kline~\cite{Kline2026} for $4$ and Singer (1938) for one. For $11$ more it names older theorems that decide them: McFarland (1970)~\cite{McFarland1970} for $2$, Muzychuk (1998)~\cite{Muzychuk1998} for $2$, Qiu (2002)~\cite{Qiu2002} for $3$, Gordon and Schmidt (2016)~\cite{GordonSchmidtSurvey} for one and Gordon (2020)~\cite{Gordon2020} for $3$, one of these with a multiplier theorem of Qiu (1995). For the remaining $8{,}562$ it names a version of our own record, among them $629$ that are new in record~3.0. On $50$ of the Zhang, Hang and Li rows it also lists Kumar's GSI-R-0019 ledger of 6 December 2026, which was withdrawn on 7 December and is not counted there as a standing statement. The lanes have no certificate for any row in this item.
\item \textbf{D.~M.~Gordon} maintains the table on which all of this rests. His comments of 13 December 2026 in a public discussion on multiplier counterexamples were read by the lanes, which do not use the Multiplier Conjecture.
\end{itemize}

\section{Limits}

The tests are necessary conditions only. A certificate is a computer-found obstruction; the soundness arguments above are sketches written by a model and have not been checked by a person. The hypotheses of the theorem of Gordon and Schmidt, of the common-power theorem and of the field descent bounds are quoted, not re-derived. Agreement of two machine checkers does not replace a human reading.

The folder \texttt{anc/} holds one line per key of the five ledgers, with the lane verdict, the deciding test, and from record~3.0 the verdict, the first public source, its date and the later public statements; \texttt{record30.py}, which recomputes these columns from the difference set table of record~3.0 and prints the numbers and the credit of every row named here; \texttt{check\_counts.py}, which recomputes the tables and the counts in the text; and \texttt{examples.py}, which recomputes the worked examples. The certificates themselves are in the replay folder of version~2.2 of the record~\cite{Record22}.

\section*{Provenance and AI use}

Human understanding: none. The arguments, programs, searches of the public record, checks and this text were produced by AI systems at the direction of A.~J.~Johnson. GPT (OpenAI), in Codex sessions, ran the lanes DSCYC-A, DSCYC-B, KUMAR-X, DSSMALL-C and DSSMALL-2 and a referee lane that recomputed the examples and read several of the cited papers. Claude (Anthropic), in Claude Code sessions, ran the critics CRIT-CYCA1, CRIT-CYCA2 and CRIT-CYCB and the search for public sources, wrote the first draft of this note, refereed it, and revised it; the revision to version~1.1 changed counts and credit to those of record~3.0 and no mathematical statement. The sessions that wrote and revised the text did not open the cited papers; they rely on the lane and referee reports for what those papers state. No person has checked the mathematics, the programs, the cited theorems or the credit lines. Two AI sessions agreeing is not an independent human check.

\bibliographystyle{plain}
\bibliography{refs}
\end{document}